\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\outdeg}{\delta^+}
\title{A sharp directed-path bound at minimum outdegree three and girth five}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle

\begin{abstract}\normalsize
Every nonempty finite oriented graph of minimum outdegree at least three and directed girth at least five contains a simple directed path of length twelve. This bound is attained by a three-diregular circulant on thirteen vertices. The lower bound is computer-assisted: a maximal pair of disjoint directed cycles and a maximal connecting path yield eight possible roots of a finite obstruction certificate. The certificate is checked by a search-free program, with a branching rule that accounts for arbitrary graph order rather than bounding the order of counterexamples. We also give an elementary length-$2g$ guarantee at minimum outdegree three and directed girth at least $g\geq3$. The sharp theorem at $g=5$ has consequences for the lifted construction and claimed upper example of Cheng and Keevash; the unrestricted maximum path length in that construction is computed separately.
\end{abstract}

\section{Introduction}

We count the length of a directed path or cycle in arcs; paths are simple and need not be induced. An oriented graph is loopless with at most one arc on an unordered pair of distinct vertices. Its minimum outdegree $\outdeg(G)$ counts distinct outneighbors, and its directed girth is the length of a shortest directed cycle, not the undirected girth of the underlying graph. Parallel arcs in the same direction, if allowed in a digraph, can be reduced to one arc without changing distinct-outneighbor counts or the available simple directed paths and cycles.

Cheng and Folz \cite{chengfolz}, Theorem 1.2, give a guarantee of $2d+1$ arcs at minimum outdegree $d$, apart from the regular tournament exception specified there. Their Conjecture 4.1 asks for $d\lceil g/2\rceil$ arcs in an oriented graph of directed girth $g$. For $d=3$ and $g=5$ this is a nine-arc assertion. In fact it follows directly from the classical two-disjoint-cycles theorem of Thomassen \cite{thomassen}; it is not the new claim pursued here. The argument is included in Section~\ref{sec:cycles}. The main result improves the bound at these parameters to its sharp value.

\begin{theorem}\label{thm:sharp}
Let $G$ be a nonempty finite loopless digraph with at least three distinct outneighbors at each vertex and no directed cycle of length less than five. Then $G$ has a simple directed path on thirteen vertices (twelve arcs). This is best possible, even among strongly connected three-diregular oriented graphs of girth exactly five.
\end{theorem}

In this formulation opposite arcs are already excluded by the girth hypothesis. The proof of the lower bound combines an elementary reduction with a finite certificate. It imposes no bound on the order of $G$; in particular, the largest number of labels in a certificate state is not a bound on the order of a counterexample.

The result also gives a discrepancy with the claimed upper example in Cheng and Keevash \cite{chengkeevash}, Proposition 2, at these same parameters. Separately, we establish the exact unrestricted path length for their outgoing-lift construction. This comparison concerns the printed journal version and the matching preprint version~4; it does not resolve the corresponding conjectures at other parameter values.

\section{Two disjoint cycles and a connecting path}\label{sec:cycles}

We use the classical fact that every finite nonempty loopless digraph of minimum outdegree at least three has two vertex-disjoint directed cycles, due to Thomassen \cite{thomassen}, as restated by Lichiardopol, P\'{o}r and Sereni \cite{lichiardopol}.

Take a terminal strongly connected component of $G$. The component exists since the condensation of a finite digraph is acyclic. Every outgoing arc of each of its vertices stays in the component; its outdegree condition is unchanged and its girth cannot decrease. We henceforth work in this strong component, again denoting it by $G$.

Let $A$ and $B$ be vertex-disjoint directed cycles of orders $a$ and $b$. A shortest directed path from $A$ to $B$ is a connector, by which we mean a directed simple path with its first vertex in $A$, its last vertex in $B$, and all $t$ internal vertices outside $A\cup B$. Start just after the departure vertex of $A$, follow $A$ up to that departure, take the connector, and then follow $B$ from its arrival vertex to its predecessor. The resulting simple path has
\begin{equation}\label{eq:concat}
a+b+t\text{ vertices, or }a+b+t-1\text{ arcs}.
\end{equation}
The same formula applies with the cycles interchanged. Since $a,b\geq5$, two disjoint cycles give a path of at least nine arcs. This establishes the particular nine-arc consequence of Conjecture 4.1 without computation.

\section{Reduction to eight roots}\label{sec:roots}

Suppose, for a contradiction to Theorem~\ref{thm:sharp}, that there is no simple path on thirteen vertices. Among all pairs of vertex-disjoint directed cycles in the strong component choose a pair maximizing $s=a+b$. For this \emph{fixed pair}, choose a connector of largest possible internal order $t$, permitting either direction. Denote its departure cycle by $A$ and its arrival cycle by $B$. By \eqref{eq:concat}, with $m=a+b+t$,
\[
10\leq a+b\leq m\leq12.
\]
If $t=0$, strong connectivity gives connectors in both directions, and maximality for the fixed pair implies both are direct arcs; therefore we may choose $a\geq b$. If $t>0$, no such interchange can be assumed. Listing the nonnegative triples satisfying $(a-5)+(b-5)+t\leq2$ with this convention gives the eight rows in Table~\ref{tab:roots}.

For a root $(m,a,b)$, label the path from \eqref{eq:concat} in order from $0$ to $m-1$. The required arcs are
\begin{equation}\label{eq:root}
\{i\to i+1:0\leq i<m-1\}
\;\cup\;
\{(a-1)\to0,\ (m-1)\to(m-b)\}.
\end{equation}
Thus $A=\{0,\ldots,a-1\}$ and $B=\{m-b,\ldots,m-1\}$, with their prescribed cycle arcs. All other adjacency is unconstrained.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\hline
$m$ & $a$ & $b$ & $t$ & Certificate records\\
\hline
10&5&5&0&13,416\\
11&5&5&1&6,058\\
11&6&5&0&12,939\\
12&5&5&2&366\\
12&5&6&1&2,069\\
12&6&5&1&1,784\\
12&6&6&0&4,130\\
12&7&5&0&3,137\\
\hline
\multicolumn{4}{r}{Total}&43,899\\
\hline
\end{tabular}
\caption{The eight roots and sizes of their explicit proof trees. Both orders of the unequal cycle sizes occur when $t>0$.}\label{tab:roots}
\end{table}

\section{Proof by finite certificate}\label{sec:certificate}

A state consists of a number $N$ of labels and a set $E$ of required arcs on those labels. A realization is an injection of the labels into the hypothetical graph preserving $E$ and the two maximal choices made in Section~\ref{sec:roots}. No unlisted arc is assumed to be absent. Three types of positive witnesses exclude realizations immediately:
\begin{description}
\item[P (path).] A directed simple path on at least thirteen labels contradicts the assumed absence of such a path.
\item[C (cycle).] A directed simple cycle disjoint from $A$ and longer than $b$, or disjoint from $B$ and longer than $a$, contradicts the maximal sum $s$. In the first case the new cycle may intersect $B$, and in the second it may intersect $A$.
\item[L (connector).] A simple connector in either direction between $A$ and $B$ with more than $t$ internal labels outside $A\cup B$ contradicts maximality of the connector for that pair.
\end{description}

At another state let $u$ be a specified label with required head set $H=\{v:(u,v)\in E\}$ of size less than three, and let $k=3-|H|$. In every realization we can choose $k$ further distinct outneighbors of $u$ outside $H$. The possible old labels initially form $\{0,\dots,N-1\}\setminus(H\cup\{u\})$. Additional heads can lie outside the current injection. Two types of positive path evidence permit exclusions:
\begin{enumerate}
\item If a required simple directed path from $w$ to $u$ has one, two, or three arcs, then $w$ cannot be chosen: the arc $u\to w$ would close a cycle of length two through four.
\item If a required simple directed path on \emph{twelve vertices} ends at $u$, every head of $u$ must lie on that path. Otherwise its extension would give a path on thirteen distinct vertices. Intersect the old-label candidates with the vertices of every such supplied path, and disallow all fresh labels if any such path is supplied.
\end{enumerate}

These rules use only the specified positive witnesses; they need not enumerate all possible exclusions. Let $S$ be the remaining set of old labels. For each $0\leq j\leq k$ (only $j=0$ if fresh labels are forbidden) and each $(k-j)$-subset $T\subseteq S$, form a child
\[
\left(N+j,\ E\cup\{(u,v):v\in T\cup\{N,\dots,N+j-1\}\}\right).
\]
New labels initially have no other specified incidence. If this family of children is empty the state is impossible.

\begin{lemma}\label{lem:cover}
Every realization of a branching state realizes at least one child.
\end{lemma}
\begin{proof}
Choose any $k$ further distinct outneighbors of the image of $u$. Every one lying in the image of the current injection corresponds to an allowed old label, since the exclusions are valid in the realizing graph. The remaining $j$ chosen heads lie outside the image; no such head can occur when a supplied twelve-vertex path prohibits it. The resulting old-label subset $T$ and number $j$ occur in the enumerated family. Map the $j$ new labels bijectively onto those as yet unlabelled distinct vertices. This extends the injection and preserves all the required arcs of that child, as well as the distinguished root cycles and connector. The argument places no restriction on other vertices or unseen arcs of the graph. Later choices can reuse a label introduced earlier whenever it satisfies their own restrictions.
\end{proof}

By Lemma~\ref{lem:cover}, a state is impossible if every child is impossible. A finite tree with all of its immediate-witness and empty-choice leaves excluded therefore excludes its root by induction. In particular this induction is valid for actual graphs of arbitrary finite order. The labels are not a finite universe in which the graph is assumed to lie.

\section{Verification of the finite trees}\label{sec:verify}

The eight explicit proof terms accompanying the source are plain-text witness files, one for each root $(m,a,b)$ in Table~\ref{tab:roots}. A word encodes a sequence of labels by \texttt{A} for zero, \texttt{B} for one, and so on. Each tree is in preorder, with records as follows.
\begin{description}
\item[\texttt{P word}, \texttt{C word}, \texttt{L word}.] Immediate-exclusion leaves. A cycle word additionally requires its closing arc.
\item[\texttt{B u words...}.] A deficient-tail branching state; \texttt{u} is a decimal label. Each word must be a simple required path ending at \texttt{u} and containing two through four vertices, or twelve vertices, supplying the two exclusion rules above. The nonempty child family is traversed in increasing $j$, then lexicographic order of the sorted old-label tuples.
\item[\texttt{D u words...}.] A deficient-tail state with the same rules, but its child family must be empty.
\end{description}

For example the root of type $(12,7,5)$ begins with
\begin{center}
\texttt{B 11 KL JKL IJKL ABCDEFGHIJKL}.
\end{center}
The first three words are short return paths excluding labels 10, 9 and 8 as new heads of 11. The full twelve-vertex path prohibits new unseen labels. Label 11 already points to label 7, so the two additional heads must be chosen from $\{0,\ldots,6\}$. The $\binom72=21$ children cover every valid choice.

The accompanying standard-library Python verifier reconstructs the root arcs in \eqref{eq:root} and the state at every node. It checks range, distinctness and direction of every listed witness, the required strict inequalities, and the endpoints and internal disjointness for connectors. At a branching state it calculates the remaining candidates, enumerates every child itself, and consumes exactly one subtree per child. It rejects premature termination, surplus records and a zero/nonzero child count inconsistent with the tag. No search heuristic or numeric bound on graph order is trusted by this verifier.

The verification yields:
\begin{center}
\begin{tabular}{lr}
\hline
Record type & Number\\
\hline
B & 8,612\\
D & 7,344\\
P & 302\\
C & 14,458\\
L & 13,183\\
\hline
Total & 43,899\\
\hline
\end{tabular}
\end{center}
Thus there are 35,287 excluded leaves and 8,612 internal branching records. By induction all eight roots are impossible, a contradiction to the chosen disjoint pair and connector. This proves the lower bound in Theorem~\ref{thm:sharp}.

A separate archived computational audit independently recovered the permitted choices by enumerating reverse paths at every deficient-tail record, matched all counts, and rejected eighteen deliberately malformed proofs. The maximum state size recorded in that audit was seventeen labels, and 3,481 child transitions introduced at least one fresh label. These historical checks are not needed to run the supplied verifier and do not impose an order bound. The certificate is a computer-assisted proof, not a proof-assistant formalization.

\section{Sharpness}\label{sec:sharp}

Take the circulant on $\mathbb Z/13\mathbb Z$ with all arcs $i\to i+1,i+2,i+3$. It is strongly connected, oriented, and both its indegrees and outdegrees are three. A directed closed walk of one through four arcs would have a positive step sum at most twelve, which cannot be congruent to zero modulo thirteen. The steps $3,3,3,3,1$ give a directed five-cycle, so the girth is exactly five. Consecutive residues form a simple path of length twelve. No path can have more than twelve arcs, since the graph has only thirteen vertices. This completes the proof of Theorem~\ref{thm:sharp}.

\section{A computation-free bound}\label{sec:elementary}

\begin{proposition}\label{prop:2g}
If a nonempty finite loopless digraph has minimum outdegree at least three and directed girth at least $g\geq3$, it has a simple directed path of length at least $2g$.
\end{proposition}
\begin{proof}
Again work in a terminal strong component and suppose there is no path of length $2g$. The disjoint-cycles theorem and \eqref{eq:concat} imply that every disjoint pair $A,B$ consists of two cycles of order $g$ and every connector between them is direct. Indeed, a larger cycle or any connector with an internal vertex would give at least $2g$ arcs.

There cannot be three disjoint cycles: direct arcs from the first to the second and from the second to the third, joined by a directed segment of the second from arrival to departure (possibly a single vertex), form a connector from the first to the third having an internal vertex.

Fix a disjoint pair $A,B$. For an external vertex $x$, take a path from $A\cup B$ to $x$ with all later vertices external to $A\cup B$. Suppose its departure lies in $A$; the other case is symmetric. The vertex $x$ cannot point to $B$, since this would make a forbidden longer connector. It has at most one head in $A$: each head there would yield a simple return cycle disjoint from $B$ by following $A$ to the original departure vertex, and two different heads give return cycles of different lengths. Every cycle disjoint from $B$ must have order exactly $g$. Therefore every external vertex has at least two outneighbors external to $A\cup B$. If the external set were nonempty it would contain a directed cycle, contrary to the exclusion of three disjoint cycles.

The graph now consists of $A$ and $B$. The girth condition forbids a chord of either $g$-cycle, so every vertex points to at least two vertices of the other cycle. Write $A=(a_0,\ldots,a_{g-1})$ with cyclic indices. If $a_i\to b$ for $b\in B$, any head of $b$ in $A$ must be $a_{i+1}$ or $a_{i+2}$: every other choice makes a return cycle shorter than $g$. Both heads must therefore occur. The unordered pair of these consecutive vertices identifies $i$ uniquely for every $g\geq3$. Thus $b$ has at most one incoming arc from $A$. At most $g$ arcs run from $A$ to $B$, but each vertex of $A$ sends at least two such arcs, a contradiction.
\end{proof}

At $g=5$ this yields ten arcs. The distinct-length disjoint-cycles conclusion of Do \cite[Corollary 10.3, pp.~16--17]{do}, applied to a terminal strong component of exact girth five, gives two disjoint cycles of respective lengths at least five and six, hence at least ten arcs by \eqref{eq:concat}. If the terminal component instead has girth at least six, the classical two-disjoint-cycles theorem already gives at least eleven arcs by the same concatenation. Thus the ten-arc consequence at the target girth also follows from these results. The sharp twelve-arc proof above does not depend on Do's result.

\section{The outgoing lift of Cheng and Keevash}\label{sec:lift}

The following separate calculation concerns the outgoing-lift construction in Cheng and Keevash \cite[Claim 6]{chengkeevash}. It is not an input to the certificate proof.

Fix $d\geq2$ and integers $1\leq a\leq b$. Take $d+1$ bases $v_1,\ldots,v_{d+1}$ and departure lengths $k_1=a$ and $k_i=b$ for $i>1$. A departure from base $v_i$ passes through $k_i-1$ new layers of $d$ vertices each and then enters any other base. Include all arcs forward between consecutive layers, from $v_i$ to its first layer and from the final layer to all other bases. For $k_i=1$ take direct arcs to all other bases. All auxiliary layer sets are disjoint.

Every vertex has outdegree $d$. A directed cycle must contain at least two bases, and a complete passage from one base to the next has length $k_i$ at departure base $i$. The two cheapest distinct bases yield girth $a+b$, in agreement with the construction's stated value.

\begin{proposition}\label{prop:lift}
For the above lift with $d\geq2$, the maximum unrestricted simple-path length is
\[
db+a+b-2.
\]
For paths starting at a base the maximum is $db+a-1$.
\end{proposition}

\begin{proof}
Before its first base a path contains at most $b-1$ auxiliary vertices. If no base occurs, the path stays within a single lift and is shorter than the asserted maximum. For each base $v_i$ used on a path, count that base together with the following auxiliary vertices up to its next base, or up to the end. This group contains at most $k_i$ vertices. No base occurs twice. Hence a path has at most
\[
(b-1)+\sum_{i=1}^{d+1} k_i = db+a+b-1
\]
vertices. Without an auxiliary prefix the bound is $db+a$ vertices.

To attain the unrestricted bound if $b>1$, start at a vertex of the first auxiliary layer of the lift of $v_2$, traverse one vertex of each of its layers, and enter $v_1$. Visit the bases $v_1,v_2,\ldots,v_{d+1}$ in that order, using full passages between them and ending after traversing the final auxiliary layer of $v_{d+1}$. For the later passage through the lift of $v_2$, choose a different vertex in each layer from the prefix. This is possible because $d\geq2$. The path is simple and attains the bound. If $b=1$, all bases alone attain it. Visiting all bases and traversing the final auxiliary layers also realizes the base-start bound.
\end{proof}

The value $db+a-1$ stated in Claim 6 agrees with the base-start calculation, but misses a possible initial auxiliary segment when the starting vertex is unrestricted. In the case $(d,a,b)=(3,2,3)$ label the four bases $0,1,2,3$, with layer sets $4$--$6$ for base 0; $7$--$9$ and $10$--$12$ for base 1; $13$--$15$ and $16$--$18$ for base 2; and $19$--$21$ and $22$--$24$ for base 3. The simple path
\[
8\to11\to0\to4\to1\to7\to10\to2\to13\to16\to3\to19\to22
\]
has twelve arcs, two more than the stated unrestricted maximum for these parameters. Its initial and later passages through the lift of base 1 use distinct copies in each layer. Proposition~\ref{prop:lift} gives the upper bound twelve, so the displayed path is optimal.

There are two distinct consequences. First, the displayed path alone disproves the claimed maximum of that particular lift. Second, Theorem~\ref{thm:sharp} contradicts the existential upper example of \cite[Proposition 2]{chengkeevash} at $d=3,g=5$, where the printed odd-girth bound $((g+1)d+g-3)/2$ equals ten. The latter consequence needs the universal theorem, not merely the counterexample to the length calculation.

The broader counterexample phenomenon for the original proposed $d(g-1)$ bound survives. For instance, $d=4,a=2,b=3$ gives a maximum of fifteen, below the proposed sixteen. More generally for fixed $g\geq4$, put $a=\lfloor g/2\rfloor$ and $b=\lceil g/2\rceil$. The corrected lift maximum $db+g-2$ is below $d(g-1)$ whenever
\[
d(g-1-b)>g-2.
\]
This is possible for every fixed $g\geq4$. No assertion is made here about the full revised conjecture of Cheng and Folz.

\section{Scope and reproducibility}

The sharp result is for the uniform class having directed girth at least five, with sharpness at girth exactly five. It makes no sharpness claim for each larger exact girth, no general lower-bound claim at other minimum-outdegree parameters, and no claim to have newly proved the classical nine-arc consequence. The classical and nearby results and the specific published comparison are cited above.

The ancillary certificate directory accompanying this source contains eight witness files (\texttt{witnesses/r*.log}) and the search-free verifier (\texttt{verify.py}). The witness contents are unchanged from the archived research files; only their extensions and the checker's filename pattern were adapted. Reproduce the lower-bound check with Python 3.9 or later:
\begin{verbatim}
cd anc/certificate
python3 -I verify.py
\end{verbatim}
The final line should read \texttt{PASS 43899 records}. The SHA-256 manifest \texttt{SHA256SUMS.log} covers the eight proof inputs and the verifier, and accompanies them in the source package. The supplied files are the inputs needed for the finite-tree check; regeneration from compact search traces or access to separate audit files is not required. Neither the trees nor their checking program are claimed to be a machine-checked proof in a formal proof assistant.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT developed the mathematical argument and finite obstruction certificate. Separate AI-assisted reviewers checked the proof reduction, certificate structure and sharpness construction. Google's Gemini reviewed the revised deductive proof, relying on the recorded certificate checks for the finite part. AI tools also assisted in preparing the checking program and manuscript.

\section*{Lean formalization}
Eleven Lean statements verify the sharp thirteen-vertex witness and general branch coverage with valid supplied local exclusions. The concrete certificate-tree archive and the universal lower bound are not formalized. The exact checked source is available in the \href{https://github.com/ZackaryLoevseth/q88-directed-path-certificate-lean/tree/8059402441dd7fd93242ac3c09c5a48c54b8a635}{public Lean companion repository}; the corresponding \href{https://github.com/ZackaryLoevseth/q88-directed-path-certificate-lean/actions/runs/52142284914}{mechanical verification workflow} is independently recorded. The Solution declarations were compiled with Lean 4.37.0-rc1 and use only standard Lean axioms.

\end{document}